\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}

\usepackage[textwidth=6.05in,textheight=8.83in,top=1.09in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,fancyhdr,tikz-cd}
\usepackage{xcolor}
\definecolor{link}{HTML}{174C70}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A non-virtually-free group with decidable domino problem},
 pdfauthor={Wentao Li},pdfsubject={Group theory and symbolic dynamics},
 pdfkeywords={Domino problem, periodic points, subshifts of finite type, HNN extensions}}
\usepackage{bookmark}
\setlist[enumerate]{leftmargin=2.15em,itemsep=2pt,topsep=5pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathcal D}
\newcommand{\blocks}{\mathcal B}
\newcommand{\HNN}{\operatorname{HNN}}
\newcommand{\src}{https://github.com/VictorLiwentao/ballier-stein-domino/blob/5f3ce24677e0e795e9d90960bc385214322f0c6f}
\newcommand{\original}{https://github.com/VictorLiwentao/math/blob/d6021c33da9c190211dc3afbb15075be7fbc1011/docs/research-notes/ballier-stein-domino/domino.pdf}
\newcommand{\lean}[3]{\href{\src/SolvedProblems/BallierStein#1.lean\#L#2}{\texttt{#3}}}
\newcommand{\mainlean}{\href{\src/Solution.lean\#L11-L22}{\texttt{BallierStein.counterexample}}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A non-virtually-free group with\\[4pt]decidable domino problem\par}
\vspace{13pt}
{\large Wentao Li\par}
\vspace{7pt}
{\small Original draft December 7, 2026 \enspace$\cdot$\enspace Revised December 25, 2026\par}
\end{center}

\begin{abstract}
We construct a two-generator group with decidable domino problem and finite subgroups of unbounded order. Every nonempty subshift of finite type on this group contains a finite orbit. This disproves conjectures of Ballier--Stein and Carroll--Penland. The construction tests one set of local rules at each stage of a sequence of virtually free groups. Feasibility of a finite system of rational linear constraints detects a tiling on a finite quotient. We retain that quotient while enlarging the next finite subgroup. Conversely, a tiling of the limit supplies a solution of the stage equations by averaging over explicit F{\o}lner sets. The retained quotients recover the full profinite completion.
\end{abstract}

\section{Introduction}\label{sec:intro}
Fix a finitely generated group and a Cayley graph. The domino problem asks whether a given finite list of local rules admits a coloring of the whole graph. On the square grid the problem is undecidable by Berger's theorem~\cite{Berger}. A group is \emph{virtually free} if it has a free subgroup of finite index. For such groups the domino problem is decidable by the monadic second-order theory of the Cayley graph~\cite{KL,MS}. Ballier and Stein proved the converse for finitely generated virtually nilpotent groups and recorded a conjecture of Ballier that it holds for all finitely generated groups~\cite[Theorem~1.1 and Conjecture~1.3]{BS}.

\begin{theorem}\label{thm:main}
There exists a group $G=\langle a,t\rangle$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A single algorithm decides, for every finite alphabet and every finite list of forbidden patterns given by word offsets, whether $G$ admits a legal coloring.
\item Every nonempty subshift of finite type on $G$ has a configuration that factors through a finite quotient of $G$.
\item $G$ has finite subgroups of unbounded order. In particular, $G$ is not virtually free.
\end{enumerate}
\end{theorem}

\noindent Theorem~\ref{thm:main} is formalized in Lean as \mainlean\ (\S\ref{sec:lean}).

This separates two decision problems on the same Cayley graph. Its full monadic second-order theory is undecidable by the characterization of virtually free groups~\cite{KL,MS}. Yet its tiling fragment, which asks for a partition of the vertices into color classes subject to finitely many local constraints, is decidable.

\paragraph{The difficulty.}
A quotient can destroy a tiling by identifying sites that must receive different colors. We therefore ask at each stage whether the rules admit a tiling on a \emph{finite quotient}. A positive answer gives a map we can preserve. A negative answer can coexist with a tiling of the intermediate group. Averaging on the limit shows that any tiling there would have made the stage test succeed.

\newpage
\subsection{The construction in context}\label{sec:context}
Bartholdi and Salo constructed a non-virtually-free group with decidable snake problem and suggested adapting their construction to the domino problem~\cite[Theorem~1.3, \S3.1 and Remark~5.8]{Snake}. We use their scheme of successive quotients of HNN extensions with growing finite bases. What changes is how each quotient is chosen. The choice depends on the next set of tiling rules, so the argument makes no assertion about the domino problem on their particular group.

Two facts guide this choice. First, in a free group the existence of an invariant probability measure on a subshift of finite type implies the existence of a finite orbit. This follows from Bowen's approximation theorem with prescribed local support~\cite[Theorem~3.4(2)]{Bowen}. Piantadosi gives a finite criterion for a periodic point~\cite{Piantadosi}, restated in~\cite[Theorem~3.5]{HM}. Second, on an amenable group a tiling gives balanced local frequencies by averaging over F{\o}lner sets. Hellouin de Menibus and Maturana Cornejo show both the necessity of these balances and the failure of ordinary edge balances to suffice on nonfree groups~\cite[Theorems~5.3 and~6.1]{HM}.

Our stage groups have relations. The finite test in \S\ref{sec:test} records a whole finite subgroup at once. A matching must move an entire coset coherently across each stable-letter edge. This gives an exact test for a finite orbit. Section~\ref{sec:growth} combines the resulting finite quotient with the one needed for growth. Section~\ref{sec:limit} proves that averaging on the limit makes this test decide unrestricted tiling there.

The resulting group has a locally finite normal subgroup with quotient $\Z$. This structure alone would give neither conclusion about tilings. For instance, taking consecutive coordinate subgroups of the direct sum $\bigoplus_{\Z}C_2$ as bases in the construction of~\cite[\S3.1]{Snake} gives the lamplighter group $C_2\wr\Z$. That group admits a nonempty subshift of finite type without finite orbits~\cite[Theorem~1.1]{Cohen}, and its domino problem is undecidable~\cite[Corollary~D]{Lamp}.

\subsection{Rules and quotients}\label{sec:rules}
Here a marking is an ordered generating pair $a,t$. A marked map preserves both generators. For a marked group $H$ we use the right edges $g\to gs$ and the left shift $(h\cdot x)(g)=x(h^{-1}g)$. For a finite alphabet $A$, a forbidden pattern is a finite list $(w_j,\alpha_j)_j$ of words in $a^{\pm1},t^{\pm1}$ and letters of $A$. It occurs at $g$ if $x(gw_j)=\alpha_j$ for every $j$. A finite list $\dd$ of forbidden patterns defines the \emph{subshift of finite type} (SFT) $X_H(\dd)\subseteq A^H$ of colorings avoiding all occurrences. The domino problem asks whether this set is nonempty.

The same words specify rules on every marked quotient, even if two offsets coincide there. Pulling back a legal coloring along a marked epimorphism preserves legality. Using words requires no decision about their equality in $H$. Conversely, for a given finite list of group offsets one can choose word representatives. Changing finite generating sets amounts to substituting fixed words. Lemma~\ref{lem:recode} below gives the nearest-neighbor formulation of~\cite[Definition~5.1]{BB}.

A coloring factors through a finite quotient if and only if its orbit is finite. Indeed, a finite orbit gives a finite-index stabilizer. The kernel of the action on the orbit is a finite-index normal subgroup fixing the coloring, so the coloring is constant on its cosets. The converse follows by translating the finite quotient coloring.

\newpage
\section{An exact finite test at one stage}\label{sec:test}
Let $K$ be a finite group given by its multiplication table, let $C<K$ be proper and let $\theta:C\to D\le K$ be an isomorphism onto $D$. Our stages are marked groups
\begin{equation}\label{eq:stage}
 H=\HNN(K,C,\theta)
   =\langle K,t\mid tct^{-1}=\theta(c)\ (c\in C)\rangle
\end{equation}
generated by $t$ and a specified $a\in K$. We use the convention $\theta(c)t=tc$. Thus a right $t$-edge from $g\theta(c)$ ends at $gtc$.

\paragraph{Why test for finite orbits?}
Already at $H=C_2*\Z$ the two tiling questions differ. Its undirected Cayley graph for the involution and the infinite cyclic generator is a $3$-regular tree. Require each vertex to choose one neighbor and each edge to be chosen exactly once. Directing all edges toward one end gives a tiling. Each vertex then has two incoming edges and one outgoing edge, as it must in any legal tiling. In an invariant distribution the expected incoming and outgoing counts coincide, by translating along each of the three directions. Thus there is no invariant distribution and hence no finite orbit.

\subsection{Reduction to edge constraints}\label{sec:recode}
Let $W$ consist of the empty word $\varepsilon$ and all suffixes of all input words. A new letter is an element of $B=A^W$. At every $g$ forbid each centered violation of $\dd$ inside $y(g)$, and impose
\begin{equation}\label{eq:words}
              y(g)_{sw}=y(gs)_w \qquad (sw\in W)
\end{equation}
for each signed generator $s$. The centered test can be included on the source of every $a$-edge. Testing inverse letters by reversing edges leaves two allowed-pair relations $R_a,R_t\subseteq B^2$.

\begin{lemma}\label{lem:recode}
On every marked quotient of $H$, the allowed-pair coloring space is equivariantly bijective to $X(\dd)$ on that quotient.
\end{lemma}
\begin{proof}
Set $y(g)_w=x(gw)$. Conversely, set $x(g)=y(g)_\varepsilon$. Induction on word length in~\eqref{eq:words} recovers $y(g)_w=x(gw)$, including when distinct words represent the same element. The centered tests now say exactly that $x$ is legal. Both maps commute with left translation.
\end{proof}

\subsection{The balance equations}\label{sec:balance}
Write $\blocks=B^K$. A block $b\in\blocks$ records the colors on $gK$ with origin $g$, so $b(j)=y(gj)$. Moving that origin to $gk$ replaces the block by $S_k b$, where $(S_k b)(j)=b(kj)$. Use variables $p_b$ for the frequency of a block at $g$ and $q_{bd}$ for the joint frequency of blocks at $g$ and $gt$. Require
\begin{equation}\label{eq:balance}
\begin{gathered}
 p_b,q_{bd}\ge0,\qquad \sum_b p_b=1,\qquad p_{S_k b}=p_b\quad(k\in K),\\
 \sum_d q_{bd}=p_b,\qquad \sum_b q_{bd}=p_d .
\end{gathered}
\end{equation}

\newpage
The two support conditions are
\begin{equation}\label{eq:support}
\begin{aligned}
  p_b>0 &\ \Longrightarrow\ (b(k),b(ka))\in R_a && (k\in K),\\
  q_{bd}>0 &\ \Longrightarrow\ (b(\theta(c)),d(c))\in R_t && (c\in C).
\end{aligned}
\end{equation}
Each failed test on the right simply sets the corresponding variable to zero. In the second line, the same pair of blocks must work for \emph{every} $c$.

\begin{proposition}\label{prop:criterion}
For the stage~\eqref{eq:stage}, the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The rules have a legal coloring on a finite marked quotient of $H$.
\item $X_H(\dd)$ supports an $H$-invariant Borel probability measure.
\item The finite system \eqref{eq:balance}--\eqref{eq:support} has a real solution.
\end{enumerate}
These conditions are decidable from the finite stage data and the input.
\end{proposition}

\begin{proof}
For (a) $\Rightarrow$ (b), pull back the coloring and take the uniform measure on its orbit. For (b) $\Rightarrow$ (c), apply Lemma~\ref{lem:recode} to a random legal coloring. Take the laws of the block at $1$ and the block pair at $1,t$. Invariance gives both marginals and invariance under $S_k$. The identity $\theta(c)t=tc$ gives the second support condition.

For (c) $\Rightarrow$ (a), the coefficients are rational. Eliminate one variable at a time by comparing every lower bound with every upper bound, writing equalities as pairs of inequalities. This is exact, including when there is no bound on one side. Back substitution chooses a rational point in each nonempty interval with rational finite endpoints. This decides feasibility and gives a rational solution if one exists.

\smallskip
\noindent\emph{Matching copies of blocks.}
Clear denominators by $N>0$ and form a set $V$ with $n_b=Np_b$ copies of each block $b$. Write $b_v$ for the block at $v\in V$. We will make $V\times K$ a right $H$-set. Let $K$ act on the second coordinate by right multiplication. It remains to specify $t$.

Pair the left cosets $rD$ with the left cosets $sC$ in any order, fixing representatives. Their numbers agree. For a fixed pair define the integer matrix
\[
                     m_{bd}=Nq_{S_r b,S_s d}.
\]
Its row sums are $n_b$, since $S_s$ permutes the blocks and $p_{S_r b}=p_b$. Its column sums are $n_d$ by the same reasoning. Partition the $n_b$ sources of type $b$ by target type $d$ with sizes $m_{bd}$. Partition the targets by source type using the same sizes. Bijections between corresponding parts give a permutation $\sigma_r$ of $V$. For every $v$ its matched pair has positive matrix entry, so~\eqref{eq:support} gives
\begin{equation}\label{eq:coset}
          \bigl(b_v(r\theta(c)), b_{\sigma_r(v)}(sc)\bigr)\in R_t
                \qquad\text{for all }c\in C .
\end{equation}
The shifts in the matrix are essential. With $Nq_{bd}$ in place of $m_{bd}$, positivity would only test the colors on $D$ and $C$ themselves. The shifted indices test exactly the desired cosets $rD$ and $sC$, while leaving both marginal counts unchanged.

\newpage
\noindent\emph{Respecting the relations.}
For this coset pair set $(v,r\theta(c))\cdot t=(\sigma_r(v),sc)$. The cosets partition both sides, making this a permutation of $V\times K$. For any $c_0\in C$ the following square commutes.
\[
\begin{tikzcd}[row sep=large,column sep=huge]
  {(v,r\theta(c))} \arrow[r,"t"] \arrow[d,swap,"\theta(c_0)"]
  & {(\sigma_r(v),sc)} \arrow[d,"c_0"]\\
  {(v,r\theta(cc_0))} \arrow[r,swap,"t"] & {(\sigma_r(v),scc_0)}
\end{tikzcd}
\]
Indeed, both horizontal arrows use the \emph{same} permutation $\sigma_r$. Matching individual $t$-edges independently would give no such guarantee. The square is precisely the relation in~\eqref{eq:stage}, so this defines a right $H$-action.

Color $(v,k)$ by $b_v(k)$. Since $p_{b_v}>0$, condition~\eqref{eq:support} checks the $a$-edges, and~\eqref{eq:coset} checks the $t$-edges. Let $L$ be the kernel of this action. Fix a point $z\in V\times K$ and give $hL$ the color of $z\cdot h$. This is well defined and respects both edge relations. Decoding gives a legal coloring on $H/L$, a group of order at most $(N|K|)!$. No freeness of the action is needed.
\end{proof}

\paragraph{Relation to the virtually free case.}
For any finitely generated virtually free $H$, (a) and (b) are also equivalent by Bowen's theorem~\cite[Theorem~3.4(2)]{Bowen}. Indeed, choose a finite-index free subgroup $L$ and representatives $R$ for $L\backslash H$. Group the letters at $fr$, $r\in R$, into one letter at $f\in L$. The new rules are finite, since for each offset $w$ the decomposition $rw=ur'$ with $u\in L$ and $r'\in R$ gives a fixed offset in $L$. Bowen gives a finite-support invariant measure obeying the same centered rules. By invariance and countability, all their translates hold almost surely. A finite $L$-orbit decodes to a point with finite $H$-orbit. The direct test above avoids computing a free subgroup or a basis.

\section{Growing the base while keeping finite quotients}\label{sec:growth}
The next stage has to serve two purposes. It must enlarge the finite base, and every quotient selected so far must still be available with its original markings.

\begin{lemma}\label{lem:growth}
For $H$ as in~\eqref{eq:stage} put $J=\langle K,tKt^{-1}\rangle$. There is an effective finite quotient $\lambda:H\twoheadrightarrow U$ that is faithful on $K$ and satisfies $|\lambda(J)|>|K|$. Moreover, $H$ is virtually free.
\end{lemma}
\begin{proof}
Pair the right cosets $Cx$ and $Dy$ and use $cx\mapsto\theta(c)y$ on each pair to obtain a permutation $e$ of $K$ with $e(cx)=\theta(c)e(x)$ for all $x\in K$, $c\in C$. On $K\times\Z/2\Z$ use the permutations
\[
 L_k(x,i)=(kx,i),\qquad T(x,i)=\bigl(e(x),i+\mathbf 1_C(x)\bigr).
\]
Since $cx\in C$ exactly when $x\in C$, we have $TL_c=L_{\theta(c)}T$. Send $k$ to $L_k$ and $t$ to $T$, and take the image $U$. This is faithful on $K$. For $k\notin C$, the second coordinates of $TL_k(1,0)$ and $L_\ell T(1,0)$ are $0$ and $1$ for every $\ell\in K$. Thus $TL_kT^{-1}\notin L(K)$, as required.

The kernel meets each conjugate of $K$ trivially. It therefore acts freely on the Bass--Serre tree of~\eqref{eq:stage}, whose vertex stabilizers are conjugates of $K$. A group acting freely without inversions on a tree is free~\cite[Chapter~I]{Serre}. The kernel has finite index.
\end{proof}

\newpage
\begin{proposition}\label{prop:successor}
Given finitely many marked finite quotients $H\twoheadrightarrow P_j$, one can construct marked epimorphisms $H\twoheadrightarrow H'\twoheadrightarrow Q$ with $Q$ finite. The group $H'$ has the form~\eqref{eq:stage} with base $K'$ of order greater than $|K|$. The old base embeds in $K'$, the map to $Q$ is faithful on $K'$, and every given map factors through $Q$.
\end{proposition}
\begin{proof}
Together with $\lambda$ from Lemma~\ref{lem:growth}, take the diagonal image
\[
       \rho:H\twoheadrightarrow Q\ \le\ U\times\prod_j P_j .
\]
Inside $Q$ set $K'=\rho(J)$, $C'=\rho(K)$ and $\theta'(x)=\rho(t)x\rho(t)^{-1}$ for $x\in C'$. Projection onto $U$ gives $|K'|>|K|=|C'|$, and $K'=\langle C',\theta'(C')\rangle$. Form $H'=\HNN(K',C',\theta')$ with a new stable letter $u$.

Send $k\in K$ to $\rho(k)$ and $t$ to $u$. For $c\in C$ the relation holds because
\[
 u\rho(c)u^{-1}=\theta'(\rho(c))=\rho(tct^{-1})=\rho(\theta(c)).
\]
The image contains $u$ and both generating subgroups of $K'$. Hence the map is onto, and $\rho(a),u$ generate $H'$. The inclusion of $K'$ in $Q$ and $u\mapsto\rho(t)$ give the second epimorphism. The composite is $\rho$. Projection recovers each prescribed map, with the values on both generators unchanged.
\end{proof}

\subsection*{Why the growth quotient alone can fail}
Take $H=C_2*\Z$, with $a$ the involution. Use the six elements of $S_3$ as colors and require
\begin{equation}\label{eq:six}
 x(ha)=x(h)\sigma,\qquad x(ht)=x(h)\tau,\qquad \sigma=(12),\quad\tau=(123).
\end{equation}
The marked epimorphism onto $S_3$ is itself a tiling. For growth one could use the symmetry group of a square $U=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle$ with $a\mapsto s$, $t\mapsto r$. The elements $s$ and $rsr^{-1}=r^2s$ generate a group of order four. But they commute. Using only $U$ would impose $[a,tat^{-1}]=1$ in the next base. Reading~\eqref{eq:six} along this relation would force $(12)$ to commute with $(23)$.

The diagonal image is generated by $(s,\sigma)$ and $(r,\tau)$. The latter has order $12$, and the former is an involution outside its cyclic subgroup and inverts it. The image has order $24$ and still maps onto $S_3$. The root color determines all other colors, so there are exactly six legal colorings on each of $S_3$ and the diagonal image and none on $U$. This example illustrates the choice in Proposition~\ref{prop:successor}.

\section{The limit and the decision algorithm}\label{sec:limit}
Start with $K_0=\langle a\rangle=C_2$, $C_0=\{1\}$ and $H_0=C_2*\Z$. Fix a computable enumeration $\dd_0,\dd_1,\ldots$ of all inputs, including the alphabet size, with a computable index for each input. Use the empty rule list on one letter at index zero.

\newpage
\subsection{Which maps survive?}\label{sec:retention}
At stage $i$, apply Proposition~\ref{prop:criterion} to $\dd_i$ on $H_i$. If feasible, choose a finite marked quotient $P_i$ with a legal coloring. Otherwise let $P_i$ be trivial, without requiring a coloring. Apply Proposition~\ref{prop:successor} with $P_i$ and the preceding $Q_{i-1}$, taking $Q_{-1}=1$. Call the outputs $H_{i+1}$ and $Q_i$. The following diagram shows two steps. All arrows preserve the markings.
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 H_i \arrow[r,two heads] \arrow[d,two heads] \arrow[dr,two heads,swap,"\rho_i"]
 & H_{i+1} \arrow[r,two heads] \arrow[d,two heads] \arrow[dr,two heads,swap,"\rho_{i+1}"]
 & H_{i+2} \arrow[d,two heads]\\
 Q_{i-1} & Q_i \arrow[l,two heads] \arrow[d,two heads]
 & Q_{i+1} \arrow[l,two heads] \arrow[d,two heads]\\
 & P_i & P_{i+1}
\end{tikzcd}
\]
Fix effective orders for all choices. A positive test can be followed by enumerating finite multiplication tables, images of the generators and colorings until a witness is found. All relators of the stage are known, and Proposition~\ref{prop:criterion} proves termination. Lemma~\ref{lem:growth} likewise permits a finite search over permutations. Thus computing a stage never requires solving the domino problem on the eventual group.

Write $F$ for the free group on the two marks, $H_i=F/N_i$ and $Q_i=F/M_i$. We have
\[
 N_i\subseteq N_{i+1},\qquad M_{i+1}\subseteq M_i,\qquad N_{i+1}\subseteq M_i.
\]
Define $G=F/\bigcup_i N_i$. For fixed $i$ and any $j$, choose $m\ge\max\{i,j\}$. Then $N_j\subseteq N_{m+1}\subseteq M_m\subseteq M_i$. This proves the existence of marked epimorphisms
\begin{equation}\label{eq:kept}
             G\xrightarrow{q_i}Q_i\twoheadrightarrow P_i
                  \qquad\text{for every }i .
\end{equation}
In particular, a positive answer gives a tiling of $G$ through a finite quotient. The map $H_{i+1}\to G$ is injective on $K_{i+1}$ because its composite with $q_i$ is. We henceforth regard the bases as nested subgroups of $G$.

\subsection{Averages on the limit}\label{sec:layers}
The exponent of $t$ defines a homomorphism to $\Z$ at each stage with the base in its kernel. These homomorphisms agree on the marks and descend to $\eta:G\twoheadrightarrow\Z$. Write $a_j=t^jat^{-j}$. The successor rule gives, inductively,
\begin{equation}\label{eq:base}
          K_{n+1}=\langle K_n,tK_nt^{-1}\rangle,\qquad
          K_n=\langle a_0,\ldots,a_n\rangle.
\end{equation}
In a word of degree zero, moving powers of $t$ to the right replaces each $a^{\pm1}$ by $a_j^{\pm1}$, where $j$ is the degree of the prefix preceding that letter. All such products using indices in $[\ell,r]$ lie in the finite group $t^\ell K_{r-\ell}t^{-\ell}$. Thus $\ker\eta$ is locally finite.

\newpage
For $n\ge 0$ consider the disjoint union
\[
           E_n=\bigsqcup_{j=0}^n K_nt^j .
\]
The layers have distinct degrees. Right multiplication by $a$ preserves each layer, since $t^ja=a_jt^j$. Right multiplication by $t$ removes the bottom layer and adds a new top one. Consequently
\begin{equation}\label{eq:folner}
 E_na=E_n,\qquad
 \frac{|E_nt\mathbin{\triangle} E_n|}{|E_n|}=\frac{2}{n+1},\qquad
 \frac{|E_nw\mathbin{\triangle} E_n|}{|E_n|}\le \frac{2|w|}{n+1}
\end{equation}
for each word $w$ of length $|w|$. The last inequality follows by removing the leftmost letter successively and using invariance of cardinality under right translation. In particular, $G$ is amenable.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:decision}
Fix $i$ and suppose there is a tiling on $G$ for $\dd_i$. Recode it by Lemma~\ref{lem:recode} and write $B_u(k)=y(uk)$ for $k\in K_i$. For $u$ uniform on $E_n$ set
\[
 p_b^{(n)}=\Pr[B_u=b],\qquad
 q_{bd}^{(n)}=\Pr[B_u=b,\ B_{ut}=d].
\]
All support constraints hold exactly. So do normalization and the row sums. The column sums are the law of $B_{ut}$, while the shifted block $S_kB_u$ equals $B_{uk}$. For any event determined by $u$, replacing $u$ by $uw$ changes its probability by at most $|E_nw\triangle E_n|/|E_n|$. Thus the column and stationarity errors tend to zero by~\eqref{eq:folner}, using fixed words for the finitely many $k\in K_i$.

The stage $i$ and its block alphabet are fixed throughout this limit. A subsequence in the finite-dimensional unit cube converges to a solution of~\eqref{eq:balance}--\eqref{eq:support}. Proposition~\ref{prop:criterion} therefore accepts. Together with~\eqref{eq:kept}, this gives
\[
 X_G(\dd_i)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \text{the stage $i$ system is feasible}
 \quad\Longleftrightarrow\quad
 X_{P_i}(\dd_i)\ne\varnothing .
\]
To decide an input, compute its index $i$, reconstruct the first $i$ transitions and return the feasibility bit at $H_i$. The empty alphabet and a forbidden empty pattern each give immediate rejection. Every operation terminates. The pullback from $P_i$ supplies the claimed finite orbit, also for patterns given by group elements by \S\ref{sec:rules}.

Finally $|K_{i+1}|>|K_i|$, and all these subgroups embed in $G$. If $G$ had a free subgroup $L$ of finite index, each finite subgroup would act freely on $G/L$ by left translation because conjugates of $L$ are torsion-free. Its order would be bounded by $[G:L]$, a contradiction. This proves Theorem~\ref{thm:main}.\hfill$\square$

\paragraph{Finite presentability.}
The group is infinitely presented. Otherwise $\bigcup_i N_i$ would be normally generated by finitely many words, all belonging to a common $N_i$. Then $G=F/N_i$ would be virtually free by Lemma~\ref{lem:growth}. The finitely presented version of the question is unaffected.

\newpage
\section{Consequences}\label{sec:consequences}
\subsection{The retained quotients are cofinal}\label{sec:profinite}
The six-color example has a converse use. For an arbitrary finite marked group we can force its multiplication rules by a coloring. The algorithm need only keep \emph{some} witness for these rules to recover the prescribed quotient.

\begin{corollary}\label{cor:profinite}
For every epimorphism $\pi:G\twoheadrightarrow P$ onto a finite group there are an index $i$ and an epimorphism $\varphi:Q_i\twoheadrightarrow P$ such that $\pi=\varphi q_i$. The canonical map $\widehat G\longrightarrow\varprojlim_i Q_i$ is an isomorphism of profinite groups.
\end{corollary}
\begin{proof}
Take alphabet $P$ and require $x(hs)=x(h)\pi(s)$ for $s=a,t$. These are finite rules. At their stage $i$, the composite $H_i\twoheadrightarrow G\twoheadrightarrow P$ witnesses feasibility, with the identity coloring on $P$. The selected quotient $P_i$ thus has a legal coloring $x:P_i\to P$.

For a word $w\in F$ write $w_i,w_G$ for its values in $P_i,G$. Reading successive edges in either direction gives
\[
                      x(w_i)=x(1)\pi(w_G).
\]
In particular $w_i=1$ implies $\pi(w_G)=1$. Hence $w_i\mapsto\pi(w_G)$ defines a surjective homomorphism $P_i\to P$. Composing with $Q_i\to P_i$ gives $\varphi$, and the factorization agrees on both generators. Applying it to $P=G/N$ shows that every finite-index normal subgroup $N$ contains some $\ker q_i$. These kernels are nested, so restricting the inverse limit to them gives the stated topological isomorphism.
\end{proof}

\paragraph{Residual finiteness and the word problem.}
If $\eta(g)\ne0$, reduction of the degree modulo a sufficiently large integer detects $g$. If $\eta(g)=0$ and $g\ne1$, some conjugate of $g$ is a nonidentity element of $K_n$ by~\eqref{eq:base}, and $q_n$ is faithful on $K_n$. Thus finite quotients separate points. For a word of degree zero, the rewriting in \S\ref{sec:layers} gives the range $[\ell,r]$ explicitly. Evaluate the original word in $Q_{r-\ell}$, which detects its conjugate in $K_{r-\ell}$ faithfully. A product with no $a_j$ factors is trivial. This gives a word algorithm.

\subsection{The number of ends}\label{sec:ends}
\begin{lemma}\label{lem:ends}
The group $G$ has one end.
\end{lemma}
\begin{proof}
If the infinite group $G$ had more than one end, Stallings' theorem~\cite{Kron,Stallings} would give a nontrivial splitting over a finite group. Every commutator in $G$ lies in the locally finite kernel of $\eta$ and hence has finite order. Consider the two possible splittings.

In an amalgam $A*_E B$ with $E$ proper in each factor, take $u\in A\setminus E$ and $v\in B\setminus E$. All positive powers of $uvu^{-1}v^{-1}$ are reduced alternating words. This contradicts the normal form theorem~\cite[Chapter~I]{Serre}.

In an HNN splitting with stable letter $s$, the two associated subgroups of the base $A$ are finite of the same order. If both are proper, choose $x$ outside their union, since two proper subgroups cannot cover a group. All positive powers of $sxs^{-1}x^{-1}$ are Britton-reduced, again a contradiction~\cite[Chapter~I]{Serre}. Otherwise both subgroups equal $A$, and $G$ is finite-by-$\Z$. The stable letter then generates a finite-index cyclic subgroup, contradicting Theorem~\ref{thm:main}.
\end{proof}

\newpage
\subsection{Four conjectures on finitely generated groups}
Three of the conjectures below concern periodicity. The same finite-orbit property rules out all three. Only the first application requires the arguments about ends and the word problem.

\begin{corollary}\label{cor:periodicity}
The same group gives a counterexample to each of the four conjectures for finitely generated groups collected by Esnay, Giocanti and Moutot~\cite[Conjectures~1--4]{EGM}.
\end{corollary}
\begin{proof}
A nonempty SFT is \emph{weakly aperiodic} if it has no finite orbit, and \emph{strongly aperiodic} if every point has trivial stabilizer. On an infinite group the latter implies the former. Call a group \emph{periodically rigid} if every weakly aperiodic SFT on it is strongly aperiodic. We follow the order of~\cite{EGM}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Strong aperiodicity.} The group is one-ended and has decidable word problem, yet every nonempty SFT has a finite orbit. A stabilizer of finite index in this infinite group is nontrivial. This contradicts the sufficiency direction in~\cite[Conjecture~2.13]{Bitar}.
\item \emph{Weak aperiodicity.} $G$ is strongly periodic in the terminology of Carroll and Penland~\cite[p.~821]{CP}, since every nonempty SFT has a finite orbit. A virtually cyclic group is virtually free, so $G$ cannot be virtually cyclic.
\item \emph{Domino problem.} Decidability together with failure of virtual freeness is precisely the counterexample to~\cite[Conjecture~1.3]{BS}.
\item \emph{Periodic rigidity.} There are no weakly aperiodic SFTs on $G$, so it is periodically rigid vacuously. It is not virtually cyclic, and its subgroup $K_0=C_2$ rules out the torsion-free virtually $\Z^2$ alternative. Bitar observed that a counterexample to the Carroll--Penland conjecture would also contradict his periodic rigidity conjecture~\cite[Conjecture~6.6 and Remark~6.7]{Bitar}.\qedhere
\end{enumerate}
\end{proof}

The distinction between finite generation and finite presentation is essential here. For example, Esnay, Giocanti and Moutot~\cite[Theorem~1]{EGM} prove failure of periodic rigidity for groups presented by at least three generators and one nonempty cyclically reduced relator. Our group admits no finite presentation.

\section{Formalization and reproducibility}\label{sec:lean}
In Lean~4 with Mathlib~\cite{Lean,Mathlib}, \mainlean\ supplies one group and a single generating pair for all three conclusions. The decision equivalence is universal over the alphabet size and the list of word patterns. A separate clause gives finite-quotient witnesses for arbitrary finite alphabets and patterns with offsets in the group itself.

The registered statement is Theorem~\ref{thm:main}. Its proof works directly with finite block frequencies, bypassing the measure-theoretic formulation in Proposition~\ref{prop:criterion}(b). The six-color calculation for~\eqref{eq:six} is also formalized. The argument excluding finite presentability and the deductions in \S\ref{sec:consequences}, including Corollaries~\ref{cor:profinite} and~\ref{cor:periodicity}, are mathematical arguments in this paper outside the registered theorem.

\newpage
\subsection*{From the proof to the code}
The table links to the exact commit archived in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-09-000046&version=1}{\mbox{PALOMAR-2026-12-09-000046}}, version~1. The construction and the decision procedure evaluate the same finite test, \lean{CertifiedStage}{10}{bit}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\toprule
Argument & Lean declarations \\
\midrule
Lemma~\ref{lem:recode}, word offsets & \lean{Recode}{138}{recode\_iff}, \lean{StageDecision}{32}{nearest\_iff}\\
Rational feasibility & \lean{Balance}{272}{solve\_correct}\\
Coset matching, \eqref{eq:coset} & \lean{HNN}{36}{match\_coset}, \lean{HNN}{66}{hnn\_quotient\_of\_counts}\\
Proposition~\ref{prop:criterion}(a) $\Leftrightarrow$ (c) & \lean{StageDecision}{166}{accepted\_iff\_finite\_tiling}\\
Lemma~\ref{lem:growth} and Proposition~\ref{prop:successor} & \lean{Growth}{63}{finite\_growth\_witness}, \lean{Growth}{142}{assemble}, \lean{GrowthTables}{154}{next}\\
Six-color example & \lean{FiniteCheck}{117}{legal\_coloring\_counts}\\
Retention, \eqref{eq:kept} & \lean{Limit}{87}{all\_relations\_preserved}, \lean{Trace}{69}{lift\_selected}\\
Finite subgroup orders & \lean{Trace}{80}{base\_faithful}, \lean{Trace}{89}{unbounded}, \lean{Domino}{181}{not\_virtually\_free}\\
Layer averages, \eqref{eq:folner} & \lean{Layers}{59}{invariant\_limit}, \lean{StageDecision}{116}{accept\_of\_tiling}\\
Both implications & \lean{Domino}{86}{stage\_sound}, \lean{Domino}{112}{stage\_complete}\\
Theorem~\ref{thm:main}(i) and (ii) & \lean{Domino}{136}{decideCode\_correct}, \lean{Domino}{164}{group\_offsets\_periodic}\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Executable content.}
The function \lean{Domino}{32}{decideCode} reconstructs the finite tables from the input index. The \lean{Inputs}{17}{scheduled} enumeration includes every rule code. On a positive stage, \lean{CertifiedStage}{15}{positive} searches finite tables, with termination guaranteed by the matching argument. One may restrict the ambient finite group to the marked image. The decider never computes a limit. No efficiency bound is asserted.

\paragraph{Reproduction.}
The project pins \href{\src/lean-toolchain}{Lean 4.35.0} and \href{\src/lake-manifest.json}{Mathlib \texttt{56a005855ea1}}. With Elan and Git installed, run
{\small
\begin{verbatim}
git clone https://github.com/VictorLiwentao/ballier-stein-domino
cd ballier-stein-domino
git checkout --detach 5f3ce24677e0e795e9d90960bc385214322f0c6f
lake exe cache get
lake build
lake env lean verification/BallierSteinExamples.lean
lake env leanchecker --fresh Solution
lake env leanchecker --fresh SolvedProblems.BallierSteinFiniteCheck
\end{verbatim}
}
\noindent The \href{\src/verification/BallierSteinExamples.lean}{audit} runs executable tests and checks the axioms of declarations in the \texttt{BallierStein} namespace against the list \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. The last two commands replay the main result and the finite example with their imports.

\paragraph{Authorship and AI use.}
GPT-6.2 Astra (OpenAI) contributed substantially to the construction, proof and writing. The \href{\original}{original manuscript}, posted on December~8, 2026, credits Wentao Li and the model. AI assistance was also used in preparing this revision and checking the references against the cited sources.

\newpage
\begingroup
\small
\phantomsection\pdfbookmark[1]{References}{refs}

\noindent\emph{Citation note.} For~\cite{Lamp,Snake,Bitar,Bowen,Cohen,HM} theorem and section numbers refer to the linked preprint versions. References to~\cite{BS,CP} use the published articles.
\endgroup
\end{document}